\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{microtype,xcolor,booktabs,fancyhdr}
\definecolor{ink}{HTML}{193B54}
\definecolor{link}{HTML}{125C78}
\usepackage[colorlinks,linkcolor=link,urlcolor=link,citecolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark,enumitem}
\hypersetup{pdftitle={A Bohr recurrent set of integers with a finitely colorable distance graph},
 pdfauthor={Ryan Alweiss (submitting contributor)}, pdfcreator={Codex (GPT-6.3 Astra Persistent) with LaTeX},
 pdfsubject={A counterexample to Katznelson's question on the integers. 100\% AI-generated preprint.},
 pdfkeywords={Bohr recurrence, chromatic recurrence, Cayley graphs, syndetic sets, Katznelson}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Cay}{\operatorname{Cay}}
\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\cyc}[1]{\Z/{#1}\Z}
\newcommand{\sph}{S^2}

\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=1.55em}
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} A Bohr recurrent set of integers\\[4pt] with a finitely colorable distance graph\par}
  \vspace{9pt}
  {\normalsize Ryan Alweiss \textit{(submitting contributor)}\par}
  \vspace{4pt}
  {\small\color{ink} 100\% AI-generated by Codex (GPT-6.3 Astra Persistent) \quad\textperiodcentered\quad Preprint \quad\textperiodcentered\quad 12 December 2026\par}
\end{center}

\begin{abstract}
We construct a symmetric set of nonzero integers that meets every Bohr
neighborhood of zero and whose distance graph has a proper coloring with
at most $48^2=2\,304$ colors. This gives a negative answer to Katznelson's question
whether Bohr recurrence implies topological recurrence. In particular,
there is a set of integers with bounded gaps whose difference set contains
no Bohr neighborhood of zero. The main step is a construction in finite
cyclic groups with a color bound independent of both the number of
characters and the required accuracy. We obtain this uniformity by
combining random sums on a product of cyclic groups with a coloring lemma
for graphs whose short closed walks have zero signed length.
\end{abstract}

\section{Introduction}\label{sec:introduction}
Color the integers with finitely many colors. Which shifts take at least
one integer to another integer of the same color? For a coloring $c$, write
\[
 R(c)=\{s\in\Z:c(x+s)=c(x)\text{ for some }x\in\Z\}.
\]
If $c$ has period $q$, then $R(c)$ contains $q\Z$. This subgroup can
also be described by a rotation of the circle. It consists of the $s$
for which $s/q$ is within $1/(2q)$ of an integer. A natural question
is whether, for \emph{every} finite coloring, one can still find a set
inside $R(c)$ by imposing finitely many such rotation conditions,
now allowing irrational rotations.

More precisely, put $\T=\R/\Z$, let $\norm{z}_{\T}$ denote distance to
zero on $\T$, and write $\norm{z}_\infty=\max_i\norm{z_i}_{\T}$ on $\T^d$.
The basic \emph{Bohr neighborhoods of zero} in $\Z$ are
\[
 B(\alpha,\varepsilon)=\{s\in\Z:\norm{s\alpha}_\infty<\varepsilon\},
 \qquad d\ge1,\quad \alpha\in\T^d,\quad \varepsilon>0.
\]
A set $S\subseteq\Z\setminus\{0\}$ is \emph{Bohr recurrent} if it meets every
such neighborhood. It is \emph{chromatically recurrent} if it meets $R(c)$
for every finite coloring $c$. The latter property implies the former.
Indeed, partition $\T^d$ into finitely many sets of diameter less than
$\varepsilon$ and color $x$ by the part containing $x\alpha$. Then
$R(c)\subseteq B(\alpha,\varepsilon)$.

Katznelson's question~\cite[\S4]{Kat} asks whether the converse holds.
Equivalently, must $R(c)$ always contain some $B(\alpha,\varepsilon)$?
For an abelian group $G$ and $E=-E\subseteq G\setminus\{0\}$, let
$\Cay(G,E)$ have edges $\{x,x+e\}$ for all $x\in G$ and $e\in E$.
A proper finite coloring of this graph for $G=\Z$ witnesses the failure of
chromatic recurrence of $E$.

\begin{theorem}\label{thm}
There exists $S=-S\subset\Z\setminus\{0\}$ containing $1$ such that
$\Cay(\Z,S)$ admits a proper coloring with at most $48^2=2\,304$ colors and
\[
  \inf_{s\in S}\norm{s\alpha}_\infty=0
  \qquad\text{for every }d\ge 1\text{ and }\alpha\in\T^d.
\]
Both $S$ and the coloring can be chosen computable.
\end{theorem}
\noindent
Thus $S$ generates $\Z$, and for every $\varepsilon>0$ and every finite
list of positive reals $\alpha_i$ there is a \emph{single} $s\in S$ with
$\norm{s\alpha_i}_{\T}<\varepsilon$ for all $i$. By symmetry we may take
$s$ positive. Using only the positive distances gives the same graph.

\subsection{Difference sets and dynamics}
Call $A\subseteq\Z$ \emph{syndetic} if it has bounded gaps, or equivalently
if finitely many translates of $A$ cover $\Z$. A set of positive integers
is a set of \emph{topological recurrence} if, for each minimal compact metric
dynamical system $(X,T)$ and each nonempty open $U\subseteq X$, it contains
an $s$ for which $U\cap T^{-s}U\ne\varnothing$. Here $T$ is a homeomorphism
and minimality means that every orbit is dense. The standard correspondence between
colorings, syndetic sets and return times~\cite[Theorem~2.3]{HKM}
gives the following consequence.

\begin{corollary}\label{cor:syndetic}
For the set $S$ of Theorem~\ref{thm}, there is a syndetic $A\subseteq\Z$
such that $(A-A)\cap S=\varnothing$. In particular, $A-A$ contains no
Bohr neighborhood of zero, and $S\cap\mathbb N$ fails to be a set of
topological recurrence.
\end{corollary}
\begin{proof}
Let $c$ be the coloring, with finite alphabet $\mathcal C$. The shift
$Tz(n)=z(n+1)$ acts on the compact metric space $\mathcal C^\Z$. Choose a minimal
nonempty closed invariant subset $X$ of the orbit closure of $c$.
Such an $X$ exists by Zorn's lemma, since any nested family of nonempty
closed subsets has nonempty intersection. Every $z\in X$
is still a proper coloring, since each edge condition is closed and all
translates of $c$ satisfy it.

Fix $z\in X$ and put $U=\{w\in X:w(0)=z(0)\}$. Then
$U\cap T^{-s}U=\varnothing$ for every $s\in S$. The sets $T^{-j}U$,
$j\in\Z$, cover $X$ by minimality, so finitely many suffice. Applying
this cover to each $T^n z$ shows that the return set
$A=\{n\in\Z:T^nz\in U\}$ is syndetic. Its differences avoid $S$,
as required.
\end{proof}

Conversely, if $A-A$ misses a set $S$ and $A+F=\Z$ with $F$ finite,
color $x$ by any $f\in F$ for which $x-f\in A$. Equal colors force
the difference into $A-A$. This explains the role of bounded gaps in
the question. They turn a single independent set into a finite coloring.

\subsection{Historical background}
The problem grew out of the study of almost periods. In 1939
Bogolyubov~\cite{Bog} proved that if $A\subseteq\Z$ has positive upper
asymptotic density, then the \emph{second} difference set
$(A-A)-(A-A)$ contains a Bohr neighborhood of zero. How much of this
structure survives in $A-A$ itself? In 1954 F\o lner obtained a
particularly close approximation. For syndetic $A$, his Theorem~3
in~\cite{FolA}, specialized to $\Z$, gives a Bohr neighborhood $B$
of zero for which
\[
 d^*\big(B\setminus(A-A)\big)=0,\qquad
 d^*(E)=\limsup_{m\to\infty}\ \sup_{a\in\Z}
    \frac{|E\cap\{a+1,\ldots,a+m\}|}{m}.
\]
His subsequent note~\cite{FolB} extended the hypothesis to $d^*(A)>0$.
Veech~\cite[Theorem~4.1]{Vee} obtained the syndetic case in his study
of the equicontinuous structure relation of minimal systems.
See Glasscock, Koutsogiannis and Richter~\cite[\S1.2]{GKR} for the
history and the equivalence of the density conventions.
Corollary~\ref{cor:syndetic} shows how little room there is to strengthen
this theorem. Even when $A$ has bounded gaps, the exceptional set
$B\setminus(A-A)$ can meet \emph{every} Bohr neighborhood of zero,
since for every such $B'$ the intersection $B\cap B'$ contains a Bohr
neighborhood of zero and hence meets $S$.

For sets of positive density one can require a stronger form of recurrence
in the complement of the difference set. K\v r\'i\v z~\cite{Kriz} constructed a chromatically recurrent set of
integers disjoint from $A-A$ for some $A$ of positive upper density
(see also Griesmer~\cite[Theorem~1.1]{GriK}). Thus positive density
alone cannot force $A-A$ to contain a Bohr neighborhood of zero.
In his manuscript on difference sets, Ruzsa~\cite[p.~12, following
Theorem~F]{Ruz} singled out the case of bounded gaps. Griesmer
showed that for every $\varepsilon>0$ there exists $A$ with upper Banach
density $d^*(A)>1/2-\varepsilon$ for which $A-A$ contains no
\emph{translate} of a Bohr neighborhood of zero~\cite[Theorem~1.2]{GriD}.
Corollary~\ref{cor:syndetic} gives bounded gaps and rules out neighborhoods
of zero, with no claim of density near $1/2$.

Katznelson's route to the question began with a problem Erd\H os
posed to him in 1987 about finite colorings of distance graphs
defined by lacunary sequences. His 2001 paper~\cite{Kat} interpreted
the problem in terms of return times and popularized the question
about rotations and general minimal systems. For historical accounts
see~\cite[\S1.2]{GKR} and~\cite[\S1]{GriS}.

Several positive results hold for restricted systems.
Host, Kra and Maass~\cite[Theorem~4.1]{HKM} proved that every Bohr
recurrent set of positive integers gives recurrence in every minimal
nilsystem. Glasscock, Koutsogiannis and Richter~\cite[Theorem~A]{GKR}
proved the corresponding result for certain towers of circle
extensions of equicontinuous systems.

There are restrictions on the distances and the number of colors as well.
For instance, a Bohr recurrent subset of $\{2^n-2^m:n,m\ge1\}$ is
chromatically recurrent by Griesmer~\cite[Proposition~2.3]{GriS}.
A proper three-coloring of an integer distance graph forces a single
$\alpha\in\T$ with $\norm{s\alpha}_{\T}\ge 1/3$ for every allowed
distance $s$~\cite[Corollary~2]{Astra}. We recall the argument in
Section~\ref{sec:three}.

A related development concerns multiple recurrence.
Alweiss~\cite[Theorem~1.14]{Alw} constructed a set meeting all
nil-Bohr neighborhoods of zero of every finite order and a finite
coloring without a monochromatic \emph{three-term progression}
with common difference in that set. See also Green~\cite{Gre}.
Avoiding such triples still allows monochromatic pairs at the same
distances. Alweiss conjectured that the single-recurrence question
also has a negative answer~\cite[Conjectures~3.1 and~3.2]{Alw}.
Theorem~\ref{thm} and Corollary~\ref{cor:syndetic} establish both
formulations of this conjecture. Alweiss also discussed the role of
topology in possible positive answers~\cite[p.~16]{Alw}. Here topology
enters the construction of the counterexample.

\subsection{Outline of the construction}
There are two competing requirements. Each list of rotation tests must
admit a step on which all rotations are small. Yet the coloring has to
separate \emph{every translate} of each such step, using the same bounded
number of colors at every scale. The first requirement is easy in a large
product. For example, among sufficiently many coordinate vectors two
have close images under any given homomorphism to $\T^d$. But using all
their differences as steps creates a clique on those vectors.

We give the coloring a choice of coordinate at each vertex. We construct
a product
$V=V_1\times\cdots\times V_{N+1}$ with a graph on each factor. A vertex
receives an integer level $k$ between $0$ and $N$, changing by at most
one along an edge. Parity distinguishes adjacent levels. Within a level
the tasks divide as follows, with an edge indexed by the factor it changes.
\[
 \underbrace{1,\ldots,k}_{\text{small components}}\qquad
 \underbrace{k+1}_{\text{extra cycle}}\qquad
 \underbrace{k+2,\ldots,N+1}_{\text{one sign}} .
\]
For the middle index we attach auxiliary cyclic coordinates and use
the difference of two coordinate vectors \emph{together with} a step
in $V_{k+1}$. This retains the pigeonhole argument while allowing a
three-coloring of the one cycle selected at the vertex.
The order of the factors is important. As Alweiss observes
in~\cite[p.~16]{Alw}, a nonzero step in $G^m$ whose entries sum to zero
can be the difference between a point and its cyclic shift. No coloring
invariant under cyclic permutations could separate that pair.

For the other two parts we use random sums of triangular waves.
A step in a late factor nearly negates a sum, so its sign suffices
away from zero. The level records where this rule could fail. In each
level, the early factors then give components of size polynomial in
a scale $g$ below which all closed walks have zero signed length.
The polynomial's degree grows with the number and precision of the
rotation tests. The local coloring lemma gives four colors
independently of that degree, using an equivariant map to a two-sphere.
The construction occupies Sections~\ref{sec:int}--\ref{sec:selector}.
We prove the equivariant mapping lemma separately in Section~\ref{sec:topology}.

\paragraph{Authorship and review.}
The proof and text are 100\% AI-generated by Codex (GPT-6.3 Astra Persistent). Ryan Alweiss
supplied the problem and is the submitting contributor. The first proof
preceded the literature review. A suggestion of Alweiss related to work of
Raanes led to a better bound on the number of colors, as explained in
Section~\ref{sec:raanes}. The proof has been checked by AI agents only.

\clearpage
\section{From finite cyclic groups to the integers}\label{sec:int}
The order of the cyclic group in the following proposition can depend on
$d$ and $\eta$, but the number of colors is absolute.
\begin{proposition}\label{prop:finite}
For every $d\ge 1$ and $0<\eta<1/8$ there are an odd integer $Q$ and
a symmetric $E\subset (\cyc{Q})\setminus\{0\}$ such that $\Cay(\cyc{Q},E)$
has a proper $48$-coloring and, for every homomorphism
$\chi:\cyc{Q}\to\T^d$, some $e\in E$ satisfies $\norm{\chi(e)}_\infty<\eta$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm} assuming Proposition~\ref{prop:finite}]
Start with $Q_1=11$ and $D_1=\{-1,1\}$. For $j\ge 2$, apply
Proposition~\ref{prop:finite} with $d=j+1$ and $\eta=\eta_j=1/(16j)$.
Let $Q_j,E_j$ be the result and put
\[
 D_j=\{a\in\Z: |a|<\eta_j Q_j,\ a\bmod Q_j\in E_j\}.
\]
For $\beta\in\T^j$, approximate its coordinates by $b_i/Q_j$ to within $1/(2Q_j)$.
Use the homomorphism with frequencies
$1/Q_j,b_1/Q_j,\ldots,b_j/Q_j$. The first coordinate supplies a representative
$a\in D_j$ and the others give
\[
 \norm{a\beta}_\infty<\eta_j+|a|/(2Q_j)<3\eta_j/2.
\]
Put $P_0=1$, $P_j=Q_1\cdots Q_j$ and
$S=\bigcup_{j\ge1}P_{j-1}D_j$. Apply the last estimate to $\beta=P_{j-1}\alpha$,
padded with zeros for $j\ge d$, to obtain the required infimum. The set $S$ is
symmetric, excludes zero and contains $1$.

\smallskip
\noindent\emph{Controlling carries.}
Think of $Q_1,Q_2,\ldots$ as successive radices. A step $P_{j-1}a$
changes digit $j$, but a carry into later digits could cancel the change
in color. We use two compatible systems of offsets so that one of them
avoids a carry, whatever the starting integer.

For each $j$ take $c_j:\cyc{Q_j}\to\cyc{48}$ proper for steps in $D_j$,
using distinct colors for the eleven residues when $j=1$.
For $\sigma\in\{1,-1\}$ let $r_j^\sigma$ be the integer in $[0,P_j)$ satisfying
$4r_j^\sigma\equiv\sigma\bmod P_j$. These offsets are compatible under
reduction since all $P_j$ are odd. The two offsets are at distance
at least $(P_j-1)/4$ from both $0$ and $P_j$, and their circular separation
is $(P_j-1)/2$, as is seen from $4r_j^\sigma\in\{P_j+\sigma,3P_j+\sigma\}$.

Define $d_j^\sigma(x)=\lfloor(x+r_j^\sigma)/P_{j-1}\rfloor\bmod Q_j$.
Color $x$ by the pair
\[
 \left(\sum_{j\ge1}
  \big(c_j(d_j^\sigma(x))-c_j(d_j^\sigma(0))\big)
   \pmod{48}\right)_{\sigma=1,-1}.
\]
Each sum is finite since $d_j^\sigma(x)=d_j^\sigma(0)$ once
$4|x|<P_{j-1}-1$. Indeed, for such $j$ the residue $r_{j-1}^\sigma$
lies far enough from $0$ and $P_{j-1}$ that adding $x$ cannot cross a
multiple of $P_{j-1}$.

For $s=P_{j-1}a$ with $a\in D_j$, the lower digits stay fixed and digit $j$
changes by $a\bmod Q_j$. The residues modulo $P_j$ giving a carry or borrow
when adding $s$ form one interval of length $|s|<P_j/8$, also for $j=1$.
The two residues $x+r_j^\sigma$ modulo $P_j$ are farther apart than this,
so at least one avoids the interval. For this sign and every $\ell>j$, compatibility gives
$r_\ell^\sigma\equiv r_j^\sigma\bmod P_j$, so adding $s$ preserves
$\lfloor(x+r_\ell^\sigma)/P_j\rfloor$. Since $P_j$ divides $P_{\ell-1}$,
digit $\ell$ stays fixed. Hence the corresponding sum changes.

\smallskip
\noindent\emph{Effectivity.}
We can always take the first successful finite
example in an exhaustive search, ordering by $Q$ and then lexicographically
by the step set and the coloring. All tests are finite and exact since
$\eta_j$ is rational and the homomorphisms are determined by a tuple of
residues modulo $Q$. Proposition~\ref{prop:finite} ensures termination.
To decide membership of an integer $s$ in $S$, only indices with
$P_{j-1}\le |s|$ are needed. The digit formula likewise computes the color
of each integer after finitely many steps.
\end{proof}

\section{A product with one exceptional coordinate}\label{sec:axes}
Fix $d,\eta$ from Proposition~\ref{prop:finite}, put $\delta=\eta/2$, and
choose $N$ so that $\T^d$ can be partitioned into $N$ sets of diameter less than
$\delta$. We use $N+1$ finite cyclic groups $V_j$ of pairwise coprime odd
orders. Each has a symmetric set $B_j$ of nonzero steps satisfying
\begin{equation}\label{eq:hit}
  \text{for every homomorphism }\chi:V_j\to\T^d,\text{ some }s\in B_j
            \text{ has }\norm{\chi(s)}_\infty<\delta.
\end{equation}
Let $V=\prod_{j=1}^{N+1} V_j$ with the Cartesian product graph. An
\emph{axis-$j$ edge} adds a step of $B_j$ in the $j$th coordinate alone.
We identify $B_j$ with its copy in $V$.

We will construct functions
\[
 t:V\longrightarrow\{0,\ldots,N\},\qquad
 h:V\longrightarrow\{1,\ldots,8\}
\]
such that for every edge $vv'$ of axis $j$,
\begin{align}
 |t(v)-t(v')|&\le1, \label{eq:lip}\\
 t(v)=t(v')=k,\quad j\ne k+1
     &\quad\Longrightarrow\quad h(v)\ne h(v'). \label{eq:except}
\end{align}

\begin{lemma}\label{lem:finish}
Properties \eqref{eq:hit}--\eqref{eq:except} imply Proposition~\ref{prop:finite}.
\end{lemma}
\begin{proof}
Take $W=\prod_{j=1}^{N+1}\cyc{q_j}$ with new pairwise coprime odd moduli
$q_j\ge3$, also coprime to $|V|$. Write $e_j\in W$ for the coordinate unit vectors.
The group $V\times W$ is cyclic of odd order. Use the steps
\begin{equation}\label{eq:lift}
    \pm(s,e_a-e_b),\qquad a\ne b,\quad s\in B_a .
\end{equation}
For any homomorphism to $\T^d$, two of the $N+1$ images of $(0,e_j)$,
say those indexed by $a,b$, have distance less than $\delta$.
Use \eqref{eq:hit} in $V_a$ to choose $s$. The image of $(s,e_a-e_b)$
has norm less than $2\delta=\eta$.

Let $c_j$ be a three-coloring of the cycle on $\cyc{q_j}$ with steps $\pm1$.
Give $(v,w)$ the color
\[
 \big(t(v)\bmod2,\ h(v),\ c_{t(v)+1}(w_{t(v)+1})\big).
\]
If the first entries agree on an edge, \eqref{eq:lip} forces the two levels to
coincide, say at $k$. For $a\ne k+1$ the second entries differ by
\eqref{eq:except}. For $a=k+1$ the third entries differ by the step
$\pm1$ in coordinate $a$ of $W$. This uses $2\cdot8\cdot3=48$ colors.
\end{proof}

\section{Coloring small subgraphs with four colors}\label{sec:local}
Fix an orientation of the edges of a finite simple graph. A traversal has
sign $+1$ along the orientation and $-1$ against it. The \emph{signed length}
of a walk is the sum of these signs, counted with multiplicity. An
orientation with signed length zero around every short closed walk
gives a consistent integer height on each small ball. The next lemma
turns those local heights into a global coloring.

\begin{lemma}\label{lem:local}
Fix $C>0$. For all sufficiently large $g$ depending only on $C$, if a graph on
at most $g^C$ vertices admits an orientation in which every closed walk of length
less than $g$ has signed sum zero, then the graph has a proper four-coloring.
\end{lemma}

We cover the graph by layers of separated pieces, using the ball-growing
method of low diameter graph decomposition. See Linial and Saks~\cite{LS},
who attribute the method to Awerbuch and to Awerbuch and Peleg.
We combine the local heights using slowly varying weights.
The number of layers may depend on $C$. To keep the color bound absolute,
we use the following fact about joins, proved in Section~\ref{sec:topology}. Write
$C_m=\cyc{m}$. The join $Y=(C_m)^{*K}$ of $K$ copies of the discrete set
$C_m$ consists of weights $p_i\ge0$ with $\sum_i p_i=1$, with a label in $C_m$
at each positive weight. Realize it in $\R^{Km}$ by putting weight $p_i$ at
the indicated label in the $i$th block and zeros elsewhere. The map $\tau$
adds $1$ to every label.
\begin{lemma}\label{lem:join}
For each positive integer $K$ there is a power of two $m\ge2$ and a
continuous map $F:(C_m)^{*K}\to\sph$ with $F(\tau z)=-F(z)$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:local}]
Use closed balls in the given graph, with infinite distance between components and to the empty set. Put $r=\lfloor g^{1/3}\rfloor$ and take an integer $K>2C+2$.
We decompose the vertices into at most $K$ layers. Each layer consists of
sets called cores. Distinct cores of the same layer are at distance greater
than $2r$ in the original graph.
Each core lies within distance $g/30$ of a specified center.

To make a layer, let $U$ initially consist of the vertices left from the previous
layers, starting with all vertices. While $U$ is nonempty take $x\in U$.
For some integer $0\le j\le g/(30r)$,
\[
 |U\cap B(x,(j+2)r)|\le(1+g^{-1/2})|U\cap B(x,jr)|.
\]
Indeed, failure at all even $j$ would force a ball to contain at least
$(1+g^{-1/2})^{\lfloor g/(60r)\rfloor}$ vertices. This exceeds $g^C$ for
large $g$. Take $U\cap B(x,jr)$ as a core with center $x$, and remove
$U\cap B(x,(j+2)r)$ from $U$. Set aside the vertices removed outside the
core for the next layer. This gives the asserted separation. The number set
aside is at most $g^{-1/2}$ times the number present at the start of the layer.
After $K$ layers fewer than one vertex remains.

Let $A_i$ be the union of the cores in layer $i$, using empty layers as needed.
For a vertex $v$ define
\[
 w_i(v)=\max(0,r-\dist(v,A_i)),\qquad
 p_i(v)=w_i(v)\bigg/\sum_{j=1}^K w_j(v).
\]
The denominator is at least $r$ and each $w_i$ changes by at most one
on an edge. On an edge $uv$ write $a=\sum_i w_i(u)$ and $b=\sum_i w_i(v)$.
The normalized weights then satisfy
\[
 \sum_i |p_i(u)-p_i(v)|
 \le \frac{1}{a}\sum_i|w_i(u)-w_i(v)|+\frac{|b-a|}{a}
 \le \frac{2K}{r}.
\]

Use $m,F$ from Lemma~\ref{lem:join}. If $p_i(v)>0$, precisely one core of
layer $i$ lies within distance $<r$ of $v$. Give this weight the label in $C_m$
equal to the signed sum on a shortest path from that core's center to $v$,
reduced modulo $m$. The path has length at most $g/30+r$.
For an oriented edge $u\to v$, if both weights in layer $i$ are positive,
the cores must agree. Otherwise their distance is at most
$(r-1)+1+(r-1)<2r$. The two paths and the edge give a closed
walk of length at most $2(g/30+r)+1<g$, so the label at $v$ is the label at
$u$ plus $1$.

The resulting points $z(v)$ of the join satisfy
\[
 \norm{z(v)-\tau z(u)}_1\le 2K/r \qquad(u\to v).
\]
Indeed the contribution of block $i$ is exactly $|p_i(v)-p_i(u)|$,
even if one weight is zero. Here $K,m,F$ are fixed as $g$ grows. Uniform continuity on the compact join
gives $\norm{F(z(v))+F(z(u))}_2<1/3$ for every edge once $g$ is large.

Realize $\sph$ as the unit sphere in the hyperplane $\sum_{i=1}^4x_i=0$
in $\R^4$. Color $v$ by the index of the largest coordinate of $F(z(v))$,
breaking ties by smallest index. This coordinate is at least $1/6$.
Indeed some coordinate has absolute value at least $1/2$, and if it
is negative the other three sum to at least $1/2$. Points of the same
color therefore have a sum of norm at least $1/3$.
\end{proof}

\subsection{The connection with Raanes's work}\label{sec:raanes}
In August 2026, Ryan Alweiss suggested adapting the equivariant maps
in Steven Raanes's work on the weak Hedetniemi conjecture~\cite{Raa}
to obtain finite colorings of abelian Cayley graphs. In particular,
Alweiss asked whether one could make such a map vary little when a
few coordinates of a word change. In Lemma~\ref{lem:local} we need
control along edges of a graph. The local heights and weights on the
join supply that control.

The first version of the proof used an antipodal three-sphere and eight
local colors, given by the index and sign of a largest absolute
coordinate. Revisiting Alweiss's suggestion led to the two-sphere
argument, reducing the local bound to four and the bound on the
integers from $96^2$ to $48^2$.

Here is the precise connection. Given a compact metric space $X$ and an
isometry $U$ of finite order, join $x$ and $y$ if $y$ is within $\delta$
of $Ux$ or $x$ is within $\delta$ of $Uy$. This is a generalized Borsuk
graph in the sense of Raanes~\cite[Definition~3.1]{Raa}. Let $V$ act
similarly on $Y$. If $F:X\to Y$ is continuous and $F(Ux)=VF(x)$,
uniform continuity makes $F$ a graph homomorphism for any prescribed
tolerance on $Y$, provided $\delta$ is small enough~\cite[Lemma~3.2]{Raa}.
On a two-sphere, even an isometry sufficiently close to the antipodal
map allows four colors at small tolerance~\cite[Lemma~3.6]{Raa}.
The end of the proof of Lemma~\ref{lem:local} applies this with $U=\tau$ and
$V$ exactly antipodal.

The dimension and group order play different roles in the two problems.
The proposed product argument in~\cite[Lemma~2.6]{Raa} invokes Basu
and Ghosh~\cite[Theorem~4.4]{BG} to obtain maps for a fixed cyclic
group in arbitrarily high dimensions. Zeiss~\cite[\S3.1, footnote~2]{Zei}
reports a gap in the four-color product argument of~\cite{Raa} and
a correction giving five colors. Our Lemma~\ref{lem:local} concerns
graphs with a signed-walk condition. Once $C$ is fixed we need only
one finite join dimension, so we may choose the group order \emph{after}
that dimension. Section~\ref{sec:topology} constructs all the maps we
need directly, independently of the fixed-group assertion.

\subsection{Sharpness of the local lemma}\label{sec:sharp}
The number four in Lemma~\ref{lem:local} is best possible. We give a
finite version of the generalized Borsuk graph construction
of~\cite[Definition~3.1]{Raa}. For any integer $g\ge3$, put $m=2g+1$,
let $U$ multiply both complex coordinates on $S^3$ by $e^{2\pi\mathrm i/m}$,
and take $\delta=1/(10m^2)$. Choose a $\delta$-net $D$ of $S^3$ of
size $O(m^8)$ in Euclidean distance. For instance, divide every side of
$[-1,1]^4$ into $\lceil4/\delta\rceil$ equal parts and choose one point
of the sphere in each small cube meeting it. Draw $a\to b$ when $\norm{Ua-b}_2<3\delta$.

For a closed walk of length $\ell<g$ and signed length $s$, with
initial point $a$, the triangle inequality and the isometry of $U$ give
$\norm{U^sa-a}_2\le 3\ell\delta$. If $0<|s|<g$, the left side is at
least $2\sin(\pi/m)\ge4/m$, a contradiction. This also excludes loops and opposite arcs, by taking $\ell=1$ and
$\ell=2$ respectively.

Suppose there were a proper coloring by the three cube roots of unity.
At $x\in S^3$ average the colors of $a\in D$ with weights proportional
to $\max(0,3\delta/2-\norm{x-a}_2)$. The colors used at $x$ and $Ux$
are disjoint, since each supporting vertex for the first is joined to
each for the second. Each average therefore lies on the boundary of
the equilateral triangle, and the two averages belong to disjoint faces.
Identifying the boundary with $\R/\Z$ gives a continuous map $f$ with
$f(x)\ne f(Ux)$. Lift it to $h:S^3\to\R$ by simple connectivity.
The continuous difference $h(Ux)-h(x)$ has constant strict sign, yet
sums to zero around a $U$-orbit. This is impossible. As $|D|=O(g^8)$,
we have $|D|\le g^9$ for large $g$. Thus three colors fail in
Lemma~\ref{lem:local} already for $C=9$.

\section{Choosing the cyclic factors}\label{sec:blocks}
We need both \eqref{eq:hit} and many specified circle coordinates on which
steps are close to a half-turn. A precedent is the use of Hamming
balls in K\v r\'i\v z's construction~\cite{Kriz}, discussed
in~\cite[\S\S2.3 and~4]{GriK}. In particular, Ruzsa's cyclic
model~\cite[Lemma~6.2]{Ruz} uses steps equal to $\pm1$ in all
but a few odd prime coordinates. Multiplication by $(p-1)/2$ in a
coordinate of order $p$ turns these two residues into near half-turns.
For chromatic lower bounds for Hamming balls about the all-ones vector
over prime fields, see Liu, Wu, Yang and Zhang~\cite[Theorem~1.5]{LWYZ}.

Here we need a sparse sample of steps and a large auxiliary coordinate
in which short relations are unlikely. The next estimate explains how
randomizing only a bounded number of the other coordinates suffices
for \eqref{eq:hit}.

\subsection{A finite set of frequencies}
Fix the $d,\delta$ of Section~\ref{sec:axes}. Choose a positive integer $r$
large enough that the trigonometric polynomial
\[
 P(z)=\prod_{\ell=1}^d \cos^{2r}(\pi z_\ell), \qquad z\in\T^d,
\]
is at most $c/2$ when $\norm z_\infty\ge\delta$, where $c$ is its constant
Fourier coefficient. Indeed
$c=(4^{-r}\binom{2r}{r})^d\ge(2r+1)^{-d}$, whereas the indicated upper
bound on $P$ can be taken to be $\cos^{2r}(\pi\delta)$. All coefficients of
$P$ are nonnegative. Let $\Lambda$ be its frequency support and put
$L=|\Lambda|$.

Suppose a finite direct product has one distinguished cyclic coordinate
and $m$ ordinary cyclic coordinates. Choose a uniform subset of
$\min(L,m)$ ordinary coordinates. In these coordinates and in the
distinguished coordinate, sample independently and uniformly.
Fill the remaining positions with fixed values. Then, for every
homomorphism $\chi$ of the product to $\T^d$, the element $s$ satisfies
\begin{equation}\label{eq:axisprob}
 \pr\big(\norm{\chi(s)}_\infty<\delta\big)\ \ge\
           (c/2)(1+m)^{-L}.
\end{equation}
To see this, for every $b\in\Lambda$ for which the character
$x\mapsto\exp(2\pi\mathrm{i}\, b\cdot\chi(x))$ is nontrivial, choose one
coordinate on which it is nontrivial. With probability at least $(1+m)^{-L}$
all chosen coordinates are sampled uniformly. In fact at most $L$ ordinary
coordinates are prescribed, and any one admissible selection has probability
$\binom{m}{\min(L,m)}^{-1}\ge (1+m)^{-L}$. Conditional on any such
selection, each nontrivial character in the expansion has mean zero, and
the others are identically one. Hence $\E P(\chi(s))\ge c$ conditionally.
Since $0\le P\le1$, the conditional probability of a hit is at least $c/2$.

\subsection{Parameters and moduli}
All parameters so far are fixed. Let $n$ be a large positive integer and put
\begin{equation}\label{eq:sizes}
 A=200(N+1),\qquad n_1=n,\qquad
 M_i=n_i^A,\qquad n_{i+1}=M_i^{L+3}\quad (1\le i\le N).
\end{equation}
In particular $n_{N+1}=n^D$ with $D=[A(L+3)]^N$ fixed. Use a distinguished
cyclic coordinate and, for each $i<j$, a block of $M_i$ further coordinates,
so that
\[
 V_j=(\cyc{Q'_j})\times
        \prod_{i<j}\prod_{\ell=1}^{M_i} (\cyc{p_{j,i,\ell}}).
\] Write $m_j=\sum_{i<j}M_i$. Choose all orders odd and
pairwise coprime, with
\begin{equation}\label{eq:orders}
 p_{j,i,\ell}>2M_i,\qquad Q'_j\ge \exp(n_j),\qquad
 \log |V_j|=O(n_j).
\end{equation}
Here and below constants in estimates may depend on $d,\eta,N,L$.

For an explicit choice, proceed in order of $j$. Let $P_0'$ be the product
of the orders already used and set $B=2P_0'(m_j+1)!$. Take the $m_j$
ordinary moduli to be $1+\nu B$ for $1\le\nu\le m_j$. A common divisor of
two would divide the difference of their indices and would be coprime to
$B$, so it must be one. Let $P_1'$ be the product including these moduli and the
previous ones, and take $Q'_j=1+2P_1'\lceil\exp(n_j)\rceil$.
For $j=1$ there are no ordinary moduli. For $j\ge2$, inductively,
\[
 \log P_1'=O\big((m_j+1)n_{j-1}+(m_j+1)^2\log(m_j+2)\big)=o(n_j)
\]
by \eqref{eq:sizes} and $m_j\le N M_{j-1}$. This proves \eqref{eq:orders}.

\subsection{The steps and their short relations}
In factor $V_j$, independently sample $n_j^2$ elements by the rule of
\eqref{eq:axisprob}. In each ordinary coordinate of modulus $p$ that was
not selected use $(p-1)/2$. Take the sampled elements and their negatives
as $B_j$. There are $|V_j|^d$ homomorphisms $V_j\to\T^d$. The probability
that \eqref{eq:hit} fails is bounded by
\[
 |V_j|^d\exp\big(-c n_j^2/(2(1+m_j)^L)\big)=o(1),
\]
since $(1+m_j)^L=o(n_j)$. The same formula covers $j=1$.

Put $g=\lfloor\sqrt n\rfloor$. With probability tending to one, in every
factor the list $s_1,\ldots,s_{n_j^2}$ of sampled elements has
\begin{equation}\label{eq:short}
 \sum_b z_b s_b=0,\quad z_b\in\Z,\quad \sum_b |z_b|<g
 \qquad\Longrightarrow\qquad z_b=0\ \text{for every }b .
\end{equation}
For any nonzero coefficient vector as above, condition on all samples
except one with nonzero coefficient $z_b$. In the distinguished cyclic
coordinate the probability of the relation is at most
$\gcd(|z_b|,Q'_j)/Q'_j\le g\exp(-n_j)$. The number of coefficient vectors
is at most $(2n_j^2+1)^g$ by encoding them as signed words padded with zeros.
Its logarithm is $O(\sqrt n\log n)=o(n)$, so a union bound proves the claim.
Fix samples satisfying both requirements.

Each step is nonzero and has an unambiguous orientation given by the
sampled list. The product graph oriented in this way satisfies the closed
walk condition of Lemma~\ref{lem:local}, since projecting a short closed
walk to each factor gives a relation in \eqref{eq:short}. In particular
the local lemma applies with this same $g$ to subgraphs on any fixed power
of $n$, for $n$ sufficiently large.

For $j>i$ let $\theta_{j,i,\ell}:V_j\to\T$ be the coordinate of modulus
$p_{j,i,\ell}$ divided by that modulus. Each $s\in B_j$ satisfies
\begin{equation}\label{eq:half}
 \norm{\theta_{j,i,\ell}(s)-1/2}_{\T}<1/(4M_i)
 \quad\text{for all but at most $L$ values of $\ell$}.
\end{equation}
This follows from the assigned residues and remains true on negating a step.

\section{Constructing the level and its coloring}\label{sec:selector}
Write $X_i=\prod_{j\le i} V_j$ and $Y_i=\prod_{j>i} V_j$ for the prefix and
suffix products. Give all subproducts their Cartesian graph distances,
allowing infinite distances between components. If $\Delta_i$ is the maximum
degree on $X_i$, then
\begin{equation}\label{eq:degree}
  1+\Delta_i\le 1+2\sum_{j\le i}n_j^2\le n_i^3,\qquad
  \log |V|=O(n_{N+1})
\end{equation}
for all sufficiently large $n$. For $v\in V$ write $v_{\le i}$ and
$v_{>i}$ for its two projections.

\subsection{Random sums}
Put $\psi(u)=1-4\norm{u}_{\T}$ and $R=2L+2$. Independently for all
$1\le i\le N$, $x\in X_i$ and $1\le\ell\le M_i$, choose a uniform
$\alpha_{i,x,\ell}\in\T$. For $(x,y)\in X_i\times Y_i$ set
\[
 F_i(x,y)=\sum_{\ell=1}^{M_i}
    \psi\left(\alpha_{i,x,\ell}+\sum_{j>i}\theta_{j,i,\ell}(y_j)\right).
\]
We use two features of these sums. First, on any edge $vv'$ of axis $j>i$,
\begin{equation}\label{eq:flip}
 |F_i(v)+F_i(v')|\le 2L+1<R.
\end{equation}
Indeed the random offsets are unchanged. We have
$\psi(u+1/2)=-\psi(u)$ and $\psi$ is $4$-Lipschitz. By \eqref{eq:half},
all but $L$ summands contribute at most $1/M_i$ each to the bound, and
the others at most two each.

Second, with $H=(N+1)R$ and $v$ fixed,
\begin{equation}\label{eq:conc}
 \pr\{|F_i(v)|<H\}\le C_H M_i^{-1/2}
\end{equation}
for a constant $C_H$ depending only on $H$. The summands are independent
uniform variables on $[-1,1]$. Each has the law of the sum of a uniform
variable on $[-1/2,1/2]$ and an independent fair choice of $\pm 1/2$.
Conditioning on the uniform variables leaves a translated binomial sum of
spacing one. Its largest atom is
$2^{-M_i}\binom{M_i}{\lfloor M_i/2\rfloor}=O(M_i^{-1/2})$ by Stirling's
formula, and at most $2H+1$ of its possible values occur in the interval.

\subsection{An integer level moving by at most one}
The quantity $|F_i|$ changes little on suffix edges, but the offsets
at the two ends of a prefix edge are independent. To control both
kinds of edges, we first round the magnitude, then take the greatest
$1$-Lipschitz minorant in the prefix variables. This is the
Pasch--Hausdorff construction on each connected component
(see Gutev~\cite[Remark~2.5]{Gut}). Define
\begin{align*}
 \sigma_i(v)&=\left\lfloor |F_i(v)|/R\right\rfloor,\\
 D_i(x,y)&=\min_{z\in X_i}\big(\dist_{X_i}(x,z)+\sigma_i(z,y)\big),\\
 t(v)&=\max\big(\{0\}\cup\{i-D_i(v):1\le i\le N\}\big).
\end{align*}
Each $D_i$ is finite and at most $\sigma_i$ since we can take $z=x$.
Any $1$-Lipschitz minorant is bounded above by each term in the minimum. On an edge of axis
$j\le i$, $D_i$ changes by at most one by the triangle inequality.
On an edge $vv'$ of axis $j>i$, we have
$\big||F_i(v)|-|F_i(v')|\big|\le |F_i(v)+F_i(v')|<R$ by \eqref{eq:flip}.
This holds with the prefix replaced by any $z$. Thus each finite term
in the minimum changes by at most one after rounding. It follows that
$t$ has property \eqref{eq:lip}.

If $t(v)=k<N$, we have $D_{k+1}(v)\ge1$, whence
$|F_{k+1}(v)|\ge R$ since $\sigma_{k+1}\ge D_{k+1}$. Thus by
\eqref{eq:flip}, the sign of $F_{k+1}$ changes on every level-$k$ edge
of axis $j>k+1$.

For axes $j\le k$ we need a different consequence. If $t(v)=k\ge1$,
there is some $i\ge k$ with $D_i(v)=i-k\le N$. At a minimizing $z$,
\begin{equation}\label{eq:witness}
 \dist_{X_i}(v_{\le i},z)\le N,\qquad
 |F_i(z,v_{>i})|<H .
\end{equation}
These witnesses will give small connected components in each level after
the suffix has been fixed.

\subsection{Bounding the components simultaneously}
Fix $1\le k\le N$ and $y\in Y_k$. Call $u\in X_k$ a center if for some
$i\in\{k,\ldots,N\}$ and some $w\in\prod_{k<j\le i}V_j$ at distance at
most $N$ from the corresponding part of $y$ we have
\[
             |F_i((u,w),y_{>i})|<H .
\]
When $i=k$ the intermediate product has a single element. Write $Z_{k,y}$
for the set of centers. Splitting $z$ in \eqref{eq:witness} into its first
$k$ coordinates and the intermediate coordinates shows that
\begin{equation}\label{eq:near}
 \{x\in X_k:t(x,y)=k\}
       \subseteq \{x\in X_k:\dist_{X_k}(x,Z_{k,y})\le N\}.
\end{equation}

For this fixed $k,y$, the events that different $u$ are centers are independent.
In fact all the random variables used for $u$ have prefix indices beginning
with $u$. For each $i$ the number of possible $w$ is at most
$(1+\Delta_i)^N$. Consequently, by \eqref{eq:sizes}, \eqref{eq:degree}
and \eqref{eq:conc}, for large $n$ the probability of being a center is at most
\[
 C_H\sum_{i=k}^N(1+\Delta_i)^N M_i^{-1/2}
 \le C_H\sum_{i=k}^N n_i^{3N-100(N+1)}
 \le n_k^{-90(N+1)}=:p_k.
\]

In an auxiliary graph on $X_k$ join distinct vertices at distance at most
$2N+1$. Its maximum degree is at most
$A_k=(1+\Delta_k)^{2N+1}\le n_k^{3(2N+1)}$.
Let $T=n_{N+1}^2$. If a component of the centers in this graph has at least
$T$ vertices it contains a connected set of exactly $T$ vertices. There are
at most $|X_k|A_k^{2(T-1)}$ such sets. Indeed each one is the set of vertices of a
walk traversing each edge of a spanning tree in both directions.
For any specified set of $T$ distinct vertices the probability that all
are centers is at most $p_k^T$. The probability of failure for
\emph{any} $k,y$ is therefore at most
\begin{align*}
 \sum_{k=1}^N |Y_k|\,|X_k|\,A_k^{2(T-1)}p_k^T
 &\le N |V|\,n^{-70(N+1)T}=o(1)
\end{align*}
by \eqref{eq:degree}. In the exponent of $n_k$ we used
$6(2N+1)-90(N+1)\le-70(N+1)$. The factor $|V|$ accounts for all
suffixes as well as the choice of a starting vertex, and its logarithm is
$O(n_{N+1})$ whereas $T=n_{N+1}^2$. No independence between suffixes
is required. Fix offsets for which every such component has size $<T$.

For any connected component of the left side of \eqref{eq:near} in the
original prefix graph, assign each of its vertices a center within distance
$N$. Centers assigned to consecutive vertices have distance at most $2N+1$.
They therefore lie in a single auxiliary component. The union of the radius-$N$ balls
around these centers thus bounds the size of the original component by
\begin{equation}\label{eq:small}
 T(1+\Delta_k)^N\le n_{N+1}^2 n_k^{3N}\le n_{N+1}^3=n^{3D}.
\end{equation}
Here $n_k^{3N}\le n_{N+1}$ by \eqref{eq:sizes} since $k\le N$.

\subsection{Finishing the coloring}
By \eqref{eq:short} and Lemma~\ref{lem:local}, every component in
\eqref{eq:small} admits a proper four-coloring. To see the parameter
dependence explicitly, take $C=7D$ in the lemma. Then $g^C\ge n^{3D}$
for all sufficiently large $n$, since $g=\lfloor\sqrt n\rfloor$.
All exponents were fixed before taking $n$ large.

For each $k\ge1$ and each fixed suffix $y$, use these four colors on the
level-$k$ slice in $X_k$. Denote this color by $h_0(v)$ and take it to be
constant on level $0$. Define
\[
 h_1(v)=
 \begin{cases}
   \operatorname{sign} F_{k+1}(v) &\text{if }t(v)=k<N,\\
   1 &\text{if }t(v)=N .
 \end{cases}
\]
Take $h=(h_0,h_1)$ with its $4\cdot 2$ possible values. On a level-$k$ edge
of axis $j\le k$, the suffix is fixed, so the two endpoints lie in the same
prefix component and $h_0$ changes. On a level-$k$ edge of axis $j>k+1$,
the sign $h_1$ changes. Thus \eqref{eq:except} holds.

In particular, the only axis for which the construction makes no demand
on $h$ at level $k$ is axis $k+1$. This is exactly the coordinate where
the cycle coloring in Lemma~\ref{lem:finish} separates the two endpoints
of a lifted edge of that axis. This proves Proposition~\ref{prop:finite}
and hence Theorem~\ref{thm}, subject only to Lemma~\ref{lem:join}.

\clearpage
\section{An exact antipodal map to the two-sphere}\label{sec:topology}
We prove Lemma~\ref{lem:join} by extending an equivariant map one
dimension at a time. The key is to square the order of the cyclic group
before each extension. This kills the new obstruction. We include the
details, in particular the effect of the nontrivial action on coefficients.

For even $m$ let $E_m$ be the infinite simplicial join of copies of $C_m$,
one for each positive integer, with the weak simplicial topology.
A map out of $E_m$ is continuous if it is continuous on each simplex.
A simplex chooses one label in each of finitely many distinct factors,
ordered by the factor indices. Translation acts freely on simplices
and preserves their order. Write $E_m^{(s)}$ for the $s$-skeleton.
Let the generator $u$ of $C_m$ act on $\sph$ by the antipodal map.

\subsection{The cohomology calculation}
Let $A$ be an abelian group with a $C_m$-action by automorphisms.
Use equivariant simplicial cochains on $E_m$ with values in $A$,
so $b(u\sigma)=u\,b(\sigma)$ and the coboundary is the alternating sum
over faces. We claim that reduction of labels $E_{m^2}\to E_m$ induces
the zero map on cohomology in every degree $r\ge3$, where $C_{m^2}$
acts on $A$ via reduction to $C_m$.

The augmented simplicial chains of $E_m$ form a free resolution of $\Z$
over $\Z[C_m]$. The action on ordered simplices is free, and any finite
cycle bounds by coning to a vertex of an unused factor. Applying
$\operatorname{Hom}_{\Z[C_m]}(-,A)$ gives the equivariant cochains.

The standard periodic resolution~\cite[Calculation~6.2.1]{Wei} has one
free generator in each nonnegative degree, the usual augmentation, and
differentials given by multiplication by
\[
 \begin{cases}
  u-1 &\text{in odd degree},\\
  N_m=1+u+\cdots+u^{m-1} &\text{in positive even degree}.
 \end{cases}
\]
Indeed, in the group ring the kernel of $u-1$ consists of the multiples of
$N_m$, and the kernel of $N_m$ is the augmentation ideal, the image of $u-1$.

Under reduction $C_{m^2}\to C_m$, send the free generator in degree $r$
of the larger group's resolution to $m^{\lfloor r/2\rfloor}$ times the
corresponding generator for the smaller group. This is a chain map because
the odd differentials reduce to $u-1$ and the even ones to $mN_m$.

This computes the same map as reduction of labels on joins, by comparison
of resolutions~\cite[Theorem~2.2.6 and \S6.7]{Wei}. Indeed, one constructs
a comparison map lifting the identity of $\Z$ degree by degree. The prescribed
image of the boundary of a free generator is a cycle, hence has a preimage.
Applying the same induction to the difference of two such maps, less the
homotopy terms already constructed, gives a chain homotopy. The argument
works over a group homomorphism by restricting the target action, since it
needs only freeness of the source and exactness of the target. Thus comparison
maps in opposite directions give inverse cohomology isomorphisms, and
the two ways of composing with reduction give the same map in cohomology.

The periodic resolution gives the groups below. Reduction acts on
representatives by multiplication by $m^{\lfloor r/2\rfloor}$.
\[
 H^r(C_m,A)=
 \begin{cases}
 \ker N_m/(u-1)A & r\text{ odd},\\
 A^{C_m}/N_m A & r>0\text{ even}.
 \end{cases}
\]
For odd $r\ge3$ and $N_ma=0$, we have $ma=(m-N_m)a\in(u-1)A$,
since $u$ acts as $1$ modulo $(u-1)A$. For even $r\ge4$ and
$ua=a$, we have $m^2a=mN_ma=N_{m^2}a$ for the action upstairs.
In either case the image is zero. This proves the claim.

\clearpage
\subsection{Extending the map one dimension at a time}
Start with an equivariant map $E_2^{(2)}\to\sph$. Construct it on one
representative of each simplex orbit and translate, proceeding in
increasing dimensions. Path connectedness gives the extensions over
edges and simple connectivity gives the extensions over triangles.

Suppose $r\ge3$ and an equivariant map $f:E_m^{(r-1)}\to\sph$ has been
constructed. Put $A=\pi_{r-1}(\sph)$, an abelian group. Since $\sph$ is
simply connected, change of basepoint is canonical. Thus maps from
oriented $(r-1)$-spheres define elements of $A$ without a choice of
basepoint path. Postcomposition with the antipodal map defines the
action of $u$ on $A$. This action need not be trivial. For $r=3$, for
example, it acts by $-1$ on $\pi_2(\sph)\cong\Z$.

For each ordered $r$-simplex $\sigma$ let $o(\sigma)\in A$ be the class
of $f$ on its oriented boundary. Equivariance gives
$o(u\sigma)=u\,o(\sigma)$. We detail the two facts about this cochain
that we need. For the usual cellular obstruction argument see
Powell~\cite[Theorem~18.4]{Pow}.

\begin{enumerate}
\item \emph{The cochain $o$ is a cocycle.}
On the $(r-1)$-skeleton of one $(r+1)$-simplex, homotope the map to be
constant on the closed star of one vertex in that skeleton. The star
is contractible, and the homotopy extends from it to the skeleton by
retracting each new simplex prism onto its bottom and sides. This is
a calculation on a single simplex, so the homotopy need not be
equivariant.

The star contains the entire $(r-2)$-skeleton. Each $(r-1)$-face
therefore has constant boundary after the homotopy. On each $r$-face,
the boundary class is now the sum of the individual $(r-1)$-face classes
with their incidence signs, by the pinch description of addition in
a homotopy group. In the alternating sum over the $r$-faces these
contributions cancel in pairs. The original boundary classes are unchanged
by the homotopy.

\item \emph{Changing $f$ in the interiors of the $(r-1)$-simplices can add
any coboundary in the complex of equivariant cochains to $o$.}
Given an equivariant $(r-1)$-cochain $b$, homotope $f$ on each orbit
representative relative to its boundary so that it is constant on a small
interior ball. One may precompose with a map collapsing the ball to its
center. Orient the ball by the simplex, and insert a representative of
the prescribed class of $b$ on the ball with its boundary collapsed.
This adds a sphere by the same pinch description of addition.

Translate each modification over its orbit. Since the action on simplices
is free and $b$ is equivariant, this realizes the specified class on every
simplex. Each incident $r$-simplex acquires the class with the corresponding
incidence sign. The change in $o$ is exactly the coboundary of $b$.
\end{enumerate}

Pull $f$ back to $E_{m^2}^{(r-1)}$ by reducing vertex labels. This preserves
equivariance since $m$ is even. Each simplex maps with its order and dimension
preserved, so the new obstruction cochain is the pullback of $o$. Its class
vanishes by the cohomology calculation. Choose an equivariant cochain whose
coboundary is the negative of this obstruction. By the second fact, modifying
the map accordingly makes the obstruction identically zero. Every boundary
map now extends over its $r$-simplex. Choosing extensions on orbit
representatives and translating gives an equivariant map
$E_{m^2}^{(r)}\to\sph$.

Iterate through dimension $K-1$ if necessary. Restricting to the first
$K$ factors gives the map of Lemma~\ref{lem:join} and completes the proof.
\hfill$\square$

\clearpage
\section{The three-color bound}\label{sec:three}
How many colors does a counterexample require? We finish with the
lower bound of four, recalling the winding-number argument in the
AI-generated note~\cite[Corollary~2]{Astra} for the case of the integers.

\begin{proposition}
Let $S=-S\subseteq\Z\setminus\{0\}$ generate $\Z$. If $\Cay(\Z,S)$ admits a proper three-coloring,
there exists $\alpha\in\T$ with $\norm{s\alpha}_{\T}\ge 1/3$ for every $s\in S$.
\end{proposition}
\begin{proof}
Write the colors as elements of $\cyc{3}$. For $s\in S$ let $b_s(x)$ be
the unique element of $\{-1,1\}$ congruent to $c(x+s)-c(x)$ modulo $3$.
Around a square with successive steps $s,t,-s,-t$, the sum of the four
increments is even, divisible by three and at most four in absolute
value. It is therefore zero. Since $b_{-s}(x+s)=-b_s(x)$, this gives
\[
 b_s(x+t)-b_s(x)=b_t(x+s)-b_t(x).
\]
For a word $s_1,\ldots,s_k$ in $S$ with sum zero, put $u_0=0$ and
$u_j=s_1+\cdots+s_j$. Summing the identity with $s=s_j$ at $x+u_{j-1}$
shows that $\sum_{j=1}^k b_{s_j}(x+u_{j-1})$ is invariant under
translation of $x$ by every $t\in S$. Thus it is a constant $B$, since
$S$ generates $\Z$. It is divisible by three and congruent to $k$
modulo two, so $B\equiv 3k\pmod{6}$.

By a diagonal subsequence choose $N_\ell\to\infty$ such that, for every
$s\in S$, the average of $b_s$ on $[-N_\ell,N_\ell]\cap\Z$ has a limit
$\rho_s$. Translating these intervals by any fixed integer leaves the
limit unchanged. Averaging the last sum gives $\sum_j\rho_{s_j}=B$.
Consequently the assignment
\[
       s\longmapsto \frac{3+\rho_s}{6}\pmod 1
\]
sums to zero on every word with sum zero. In particular it respects
negatives, so it extends to a homomorphism $\Z\to\T$. Write it as
$x\mapsto x\alpha$. Since $-1\le\rho_s\le1$, its values on $S$ lie in
$[1/3,2/3]$ modulo one.
\end{proof}

The generating assumption can be dropped. If $S$ is nonempty and
generates $q\Z$ with $q>0$, restrict the coloring to that subgroup
and apply the proposition to $S/q$. Given a separating character
$\beta$ for $S/q$, any $\alpha$ with $q\alpha=\beta$ works for $S$.
The constant $1/3$ is sharp already for $S=\{\pm1,\pm2\}$. Reduction
modulo three is a proper coloring, and among $0,\alpha,2\alpha$ two
points always have circle distance at most $1/3$.

\paragraph{Where the argument changes at four colors.}
With four colors a square can run once around all four colors.
For example, take the proper coloring of the distance graph for
$\{\pm1,\pm2\}$ obtained by repeating $0,1,3,2$. Starting at zero,
the steps $1,2,-1,-2$ carry the colors $0,1,2,3,0$. If we list the
colors in the cyclic order $0,1,2,3$, all four increments on this
square lift to $+1$. Their sum is four, so the square cancellation
in the proof can fail.

Theorem~\ref{thm} and the proposition place the smallest possible
chromatic number of a Bohr recurrent distance graph on $\Z$ between
$4$ and $2\,304$. The example in Section~\ref{sec:sharp} proves
sharpness only for the local coloring lemma. Can a Bohr recurrent
distance graph on the integers itself be colored with four colors?

\clearpage
\begingroup
\small
\setlength{\emergencystretch}{2em}
\phantomsection

\endgroup
\end{document}